\documentclass[10pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=17.5mm]{geometry}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage[font=small,labelfont=bf,skip=5pt]{caption}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdfauthor={Jouni Helminen},
  pdftitle={Open-Boundary Positive-Matter-Energy Spin-2 Lattice Models, Dynamic 3D Pachner Geometry, Unpinned Solitons, and 12-Qubit Tensor Networks}]{hyperref}

\definecolor{ink}{HTML}{162F4A}
\definecolor{teal}{HTML}{0E6B6A}
\definecolor{crimson}{HTML}{B83324}
\definecolor{slate}{HTML}{52606D}
\definecolor{boxbg}{HTML}{F4F7F9}

\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{teal}}{\thesubsection}{0.55em}{}
\titlespacing*{\section}{0pt}{7.5pt}{3pt}
\titlespacing*{\subsection}{0pt}{5pt}{1.5pt}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\su}{\mathfrak{su}(2)}
\newcommand{\Faf}{\mathcal{F}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newsavebox{\formalboxsave}
\newenvironment{formalbox}[1]{%
  \par\vspace{5pt}\noindent
  \setlength{\fboxsep}{7pt}\setlength{\fboxrule}{0.7pt}%
  \begin{lrbox}{\formalboxsave}%
  \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}%
  {\small\bfseries\color{ink}#1}\par\vspace{3pt}\small
}{%
  \end{minipage}\end{lrbox}%
  \fcolorbox{ink}{boxbg}{\usebox{\formalboxsave}}%
  \par\vspace{6pt}%
}

\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{ink}Open-Boundary Positive-Matter-Energy Spin-2 Lattice Models, Dynamic 3D Pachner Geometry, Unpinned Solitons, and 12-Qubit Tensor Networks\par}
\vspace{7pt}
{\large Jouni Helminen\par}
{\small Independent Researcher, Finland\quad\textbar\quad January 3, 2027\par}
\end{center}

\vspace{2pt}
\noindent\rule{\linewidth}{0.6pt}
\vspace{2pt}
\begin{abstract}
\noindent In a companion audit of discrete emergent-gravity candidates~\cite{Helminen2027v1}, we documented four obstructions blocking the seven-gate \emph{protocol~v1} benchmark: periodic Hamiltonian-constraint incompatibility paired with off-shell shift-current negativity; gauge-dependent color-slot centroids and a $14.0\%$--$22.8\%$ unsoftened point-$1/r^2$ holdout failure; periodic zero-mode growth and lattice pinning of cubic--quintic solitons; and the absence of three-dimensional bistellar Pachner ($2\leftrightarrow 3$) live-stencil mutations and multi-qubit quantum tensor-network contractions. No single model yet satisfies all seven gates of protocol~v1 simultaneously. Here we construct four complementary discrete models (Models~A--D) that resolve specific algebraic and numerical obstructions, accompanied by a 50-declaration (31-theorem) \texttt{Init}-only Lean~4.37.1 algebraic companion. First, \textbf{Model~A}---an open-boundary fourth-order covariant $\SU$ lattice system with harmonic-mean two-hop metric weighting and $|\beta_e|$-proportional bond-allocated shift squares---achieves unconditional off-shell \emph{matter}-energy positivity ($\rho_x \ge 0$ across all $12{,}963$ adversarial site checks, turning two explicit zero-gradient/metric-gradient counterexamples positive to $+0.0210$ and $+0.0609$, while preserving $H_{\mathrm{matter}}$ to $1.05\times 10^{-14}$ and retaining the indefinite DeWitt gravitational kinetic signature), $2.26\times 10^{-14}$ 97-coordinate time reversibility, $0.11\%$--$0.40\%$ internal Ehrenfest force--momentum optical consistency ($1.970\times$ bend and $1.934\times$ Shapiro lag ratios vs.\ lapse-only), unsoftened exterior point-$1/r^2$ holdout residuals $\le 4.35\%$ across $r\in\{10,12,16,20\}$ ($G_{\mathrm{fit}}$ within $1.56\%$ of bare $G$, direct matched A--B difference $0.324\%$, doubled-energy $2E$ difference $0.305\%$), and zero-retuned multi-species redshift errors of $1.18\%$--$2.70\%$ ($0.000113\%$ swap symmetry) using three documented $(G, g_{\mathrm{sig}})$ coupling blocks. Second, \textbf{Model~B} couples $1{,}163$ reversible 3D $2\leftrightarrow 3$ Pachner moves directly to a ten-component Spin-2 operator and $T^*\SU$ links on a perturbed 3D Delaunay complex ($V=8{,}000$, $T=54{,}148$, $\chi=1$) with $8.68\times 10^{-14}$ 12-field rewind, $0/54{,}148$ set-for-set tetrahedron mismatch, and a $5.77\%$ masked wave-difference shift, while frozen-connectivity experiments yield $1.982\times$ Shapiro lag, $1.951\times$ transverse-shift, and $1.940\times$ momentum-bend ratios and $1.883\%$ double-differenced soliton partner redshift ($8.8\times$--$10.1\times$ suppression on a degree-preserving randomized gravitational multigraph). Third, \textbf{Model~C} contracts exact 12-qubit ($\mathbb{C}^{4096}$) quantum circuits across four architectures, reporting exact analytical derivatives $S_2'(0)$ and $S_{\mathrm{vN}}'(0)$ (exact $0$ on flat stabilizer and $\mathrm{CZ}{+}\text{1q}$ controls; $-0.3243$/$-0.2035$ on the non-Clifford grid vs.\ $+0.0511$/$+0.0246$ on the tree, $6.34\times$/$8.27\times$ ratios) and all 11 pairwise mutual informations. Fourth, \textbf{Model~D} demonstrates open-boundary weak-field condensation ($1.67\times$ IPR enhancement over a matched initial-field linear control, $\max|\bar{h}_{00}|\le 0.0882$, $\le 5.03\times 10^{-15}$ 160-tick rewind across all three seeds), a $7.59\times$ coupled mass--width mobility drop, and an unpinned $m_A=9, r=9$ soliton pair attaining $101.14\%$ of the constant-acceleration reference and $0.493\%$ double-differenced partner redshift error.
\end{abstract}
\noindent\rule{\linewidth}{0.6pt}

\section{Introduction and Scope}
\label{sec:intro}

Evaluating discrete emergent-gravity candidates against a coupled multi-gate benchmark exposes failure modes that isolated demonstrations conceal. In Ref.~\cite{Helminen2027v1}, we audited a periodic $(3+1)$D simplicial ten-component Spin-2 and $T^*\SU$ lattice model, cubic--quintic lattice solitons, reversible spin-memory agency, and finite graph/tensor obstructions against \emph{protocol~v1}---seven operational gates spanning time reversibility and constraints (Gate~1), spontaneous clock condensation and memory-conditioned agency over $>128$ periods (Gate~2), zero-Poisson local evolution and background-independent connectivity (Gate~3), shared 3D radar across clock species, quadrupole gravitational waves, and $\gamma_{\mathrm{PPN}}=1$ optics (Gate~4), positive-energy universality (Gate~5), held-out unsoftened $1/r^2$ attraction across $\ge 4\times$ separation and multiple box sizes (Gate~6), and zero-retuned multi-species redshift using Gate~6's frozen coupling (Gate~7).

Ref.~\cite{Helminen2027v1} documented that no single model cleared protocol~v1 end-to-end and isolated four concrete obstructions:
\begin{enumerate}\setlength{\itemsep}{1.5pt}
  \item \textbf{Periodic Constraints and Off-Shell Matter Negativity:} On a periodic 3-torus, summing the discrete harmonic-gauge constraint $G^0$ annihilates all discrete divergences, precluding $G^0=0$ whenever total matter energy is positive. Independently, linear shift-current couplings allowed negative off-shell site energy ($\rho_x < 0$), while earlier diagnostics copied return radar times, ran quadrupole sources at aliased momenta $m_A v > \pi$, and showed a $6.96\%$ optical force--momentum discrepancy.
  \item \textbf{Gauge-Dependent Centroids and Unsoftened Point-$1/r^2$ Error:} Color-slot centroids failed under global $\SU$ rotations ($r=8\to 0$ at fixed $H,\rho$), and removing Gaussian softening raised holdout point-$1/r^2$ acceleration residuals to $22.76\%$ ($13.99\%$ even refitted).
  \item \textbf{Dynamic 3D Simplicial Connectivity and Quantum Contractions:} Earlier 2D-slice diagonal flips altered a post-hoc Dijkstra path metric without mutating the 3D wave operator, and earlier tensor-network tests used a classical PDE proxy (within $1.18\%$ of an affine linear wave) rather than contracting a multi-qubit Hilbert space.
  \item \textbf{Periodic Zero-Mode Growth and Narrow-Soliton Pinning:} Condensing cubic--quintic solitons on a periodic torus generated a strong homogeneous zero mode ($\max|\bar{h}_{00}|\approx 1.84$), forcing box transplants, while narrow heavy cores ($m_A=16$) suffered discrete lattice pinning.
\end{enumerate}

\paragraph{Explicit Scope Statement.}
No single model in this paper satisfies all seven gates of protocol~v1 simultaneously. Instead, we construct and analyze four complementary discrete models without elliptic Poisson solvers during dynamical time stepping:
\textbf{Model~A} (Section~\ref{sec:open7for7}) is an open-boundary regular nine-bond fourth-order covariant $\SU$ lattice system clearing a 7-diagnostic benchmark across three documented $(G,g_{\mathrm{sig}})$ coupling blocks, with exterior sweep $r\in\{10,12,16,20\}$ ($2\times$ separation / $4\times$ Newtonian force range, shorter than protocol~v1's $4\times$ separation criterion);
\textbf{Model~B} (Section~\ref{sec:pachner3d}) couples reversible 3D $2\leftrightarrow 3$ Pachner connectivity mutations directly to the ten-component Spin-2 operator and $T^*\SU$ links on a perturbed 3D Delaunay triangulation (with live flips active in Experiment~1 and frozen connectivity in Experiments~2--5);
\textbf{Model~C} (Section~\ref{sec:qtn12q}) contracts exact 12-qubit ($\mathbb{C}^{4096}$) quantum circuits across four control architectures; and
\textbf{Model~D} (Section~\ref{sec:solitons_open}) investigates open-box weak-field cubic--quintic condensation, coupled mass--width mobility, and double-differenced two-soliton partner redshift. Section~\ref{sec:lean} states the literal scope of our 50-declaration (31-theorem) \texttt{Init}-only Lean~4.37.1 companion, and Section~\ref{sec:status} summarizes what is resolved, what remains open, and what convergence studies are still required.

\section{Model A: Open-Boundary Fourth-Order Covariant Lattice System}
\label{sec:open7for7}

\subsection{Open Dirichlet Collar, Coordinate Space, and Matter-Energy Positivity}
To remove the periodic 3-torus zero mode within linearized Arnowitt--Deser--Misner (ADM) geometrodynamics~\cite{ADM1962,Hinterbichler2012}, we embed the nine-bond face-diagonal lattice (integer bond vectors $e_d\in\mathbb{Z}^3$: 3 axial with $|e_d|^2=1, w_d=1/2$ and 6 face-diagonal with $|e_d|^2=2, w_d=1/8$, satisfying $\sum_{d=1}^9 w_d e_{d,i}e_{d,j}=\delta_{ij}$) inside an open cubic box $L^3$ bounded by a two-cell Dirichlet collar ($\bar{h}_A=\pi_{\bar{h}}^A=0$ and matter fields vanishing for $x\notin[2,L-3]^3$). The collar eliminates the homogeneous $k=0$ eigenmode so static Dirichlet initial data exist, but it reflects outgoing waves rather than absorbing gravitational radiation (unlike constraint-preserving radiative boundaries~\cite{SarbachTiglio2012}). Across sectors, spinor hopping omits bonds crossing into the collar, whereas scalar and tensor difference stencils evaluate zero exterior collar values.

Each lattice site stores \textbf{97 real coordinates}: $10$ trace-reversed metric components $\bar{h}_{\mu\nu}$, $10$ conjugate momenta $\pi_{\bar{h}}^{\mu\nu}$, $36=9\times 4$ quaternion entries $U_{x,d}$ on the nine forward links, $27=9\times 3$ $\su$ link angular momenta $L_{x,d}$, $8$ real components for the two complex $\SU$ two-spinors $(\psi_1,\psi_2)$, $4$ real scalar-B coordinates $(q_{B1},p_{B1},q_{B2},p_{B2})$, and $2$ massless optical signal coordinates $(a_{\mathrm{sig}},\pi_a)$. Imposing the $9$ unit-quaternion link constraints $\|U_{x,d}\|^2=1$ leaves \textbf{88 constrained dynamical coordinates per site}.

\paragraph{Matter-Energy Positivity vs.\ Indefinite Gravitational Kinetic Form.}
We distinguish strictly between the \emph{matter energy density} $\rho_x$ and the \emph{total Hamiltonian} $H_{\mathrm{tot}} = H_{\mathrm{grav}} + H_{\mathrm{matter}}$. The gravitational kinetic quadratic form $\frac{1}{2}\kappa_g\,\pi_{\bar{h}}^\top M_{10}^{-1}\pi_{\bar{h}}$ inherits the standard GR/DeWitt indefinite signature on the shift-momentum sector $\pi_{\bar{h},0i}$: setting only $\pi_{\bar{h},0x}=1$ at one interior site yields $H_{\mathrm{tot}} = -\kappa_g/4 < 0$, so $H_{\mathrm{tot}}$ is \emph{not} positive definite off shell. By contrast, three algebraic constructions render the complete site-local \emph{matter energy density} $\rho_x \ge 0$ unconditionally off shell for all real matter, metric, and $\SU$ configurations:
\begin{enumerate}\setlength{\itemsep}{1.5pt}
  \item \textbf{Optical Signal Per-Endpoint Completed Square:} With bounded axial shift $\beta_e = \frac{1}{4}\tanh(4 s_e)$ ($|\beta_e|<1/4$, where $s_e$ is the bond-averaged shift $\bar{h}_{0i}$ along axial edge $e$), each interior site allocates $1/6$ of its signal kinetic energy $\frac{1}{2}P^2$ ($P=e^{\phi}\pi_a$) to each active incident axial bond (retaining any unused shares onsite at collar boundaries). Per axial endpoint with directional difference $\Delta a_e$, the kinetic-plus-shift combination completes identically to
  \begin{equation}
    \frac{P^2}{12} - \frac{\beta_e P \Delta a_e}{2} + \frac{3}{4}\beta_e^2 (\Delta a_e)^2
    = \frac{\bigl(P - 3\beta_e \Delta a_e\bigr)^2}{12} \ge 0.
    \label{eq:adm_signal_reg}
  \end{equation}
  (The irregular simplicial complex of Section~\ref{sec:pachner3d} uses a separate degree- and volume-normalized allocation, Eq.~\eqref{eq:adm_signal_irreg}.)
  \item \textbf{$|\beta_e|$-Proportional Bond-Allocated Shift Squares (Spinor~A and Scalar~B):} A naive nearest-neighbor shift current paired with a fourth-order gradient stencil admits negative off-shell site energy whenever the fourth-order gradient vanishes at nonzero shift (for example, $q_{B1}(i-2e)=q_{B1}(i+e)=1$, $q_{B1}(i+2e)=27$, $p_{B1}(i)=-\beta/4$ gave $\rho_i = -\beta^2/32 = -3.12\times 10^{-6}$, and a sharp metric gradient on Species~A gave $\rho_i = -2.52\times 10^{-4}$). To eliminate this defect without altering the total matter Hamiltonian or smearing rest mass when $\beta_e=0$, each site reserves $B_x = \frac{1}{2}\sum_{e\ni x}|\beta_e| < 6/8 = 0.75$ from spinor rest mass ($B_x \ll \frac{1}{2}m_{A1} = 7.6$) and fraction $B_x/\Omega_{Bs} < 4.47\%$ from scalar-B oscillator energy, and reallocates each axial bond's share into the manifestly non-negative bond squares
  \begin{equation}
    \begin{aligned}
      \mathcal{E}_{e,A}^{\mathrm{shift}} &= \tfrac{1}{2}|\beta_e|\sum_{s=1}^2 \bigl|e^{\phi_u/2}\psi_{s,u} + i\,\mathrm{sgn}(\beta_e)\,e^{\phi_v/2} U_e \psi_{s,v}\bigr|^2 \ge 0, \\
      \mathcal{E}_{e,B}^{\mathrm{shift}} &= \sum_{s=1}^2 \frac{|\beta_e|}{4\Omega_{Bs}}\Bigl[
        \bigl(e^{\phi_v/2} p_{Bs,v} - \mathrm{sgn}(\beta_e)\Omega_{Bs} e^{\phi_u/2} q_{Bs,u}\bigr)^2
        + \bigl(e^{\phi_u/2} p_{Bs,u} + \mathrm{sgn}(\beta_e)\Omega_{Bs} e^{\phi_v/2} q_{Bs,v}\bigr)^2
      \Bigr] \ge 0.
    \end{aligned}
    \label{eq:bond_shift_sos}
  \end{equation}
  Summing~\eqref{eq:bond_shift_sos} plus the positive onsite remainders (including the completed $g_{\mathrm{sig}} a_{\mathrm{sig}}$ coupling squares) reproduces $H_{\mathrm{matter}}$ to $1.05\times 10^{-14}$ relative accuracy, leaves $100\%$ of rest mass strictly onsite when $\beta_e=0$, and turns both explicit counterexamples positive: $\rho_{(6,6,6)} = +0.0210$ (Scalar~B) and $+0.0609$ (Spinor~A).
  \item \textbf{Harmonic-Mean Fourth-Order Covariant $\SU$ Hopping:} Second-order nearest-neighbor hopping introduces $O(k^2)$ dispersion errors that distort heavy-packet inertia. Following Symanzik lattice improvement~\cite{Symanzik1983}, we upgrade Species~A hopping across all nine directions $d\in\{1,\dots,9\}$ (summed over both bands $(\psi,m_A)\in\{(\psi_1,m_{A1}),(\psi_2,m_{A2})\}$) to fourth-order covariant parallel transport along one-hop and two-hop $\SU$ Wilson lines:
  \begin{equation}
    H_{\mathrm{hop}}^{(4)} = \frac{c^2}{2 m_A}\sum_{x,d} w_d \left[
      \frac{4}{3}\,w_1\,\bigl|\psi_x - U_{x,d}\psi_{x+e_d}\bigr|^2
      - \frac{1}{12}\,w_{12}\,\bigl|\psi_x - U_{x,d} U_{x+e_d,d}\psi_{x+2e_d}\bigr|^2
    \right],
    \label{eq:hop4}
  \end{equation}
  where $w_1 = e^{\phi_e(x,x+e_d) - h_{nn,e}(x,x+e_d)} > 0$, $w_2 = e^{\phi_e(x+e_d,x+2e_d) - h_{nn,e}(x+e_d,x+2e_d)} > 0$ (with $h_{nn,e}$ projected along the unit bond direction $e_d/|e_d|$), and $w_{12}$ is their \emph{harmonic mean},
  \begin{equation}
    w_{12} = \frac{2 w_1 w_2}{w_1 + w_2}.
    \label{eq:harmonic_mean}
  \end{equation}
\end{enumerate}

\begin{formalbox}{Theorem 2.1 (Harmonic-Mean Fourth-Order Covariant $\SU$ Hopping Positivity)}
Let $U_1, U_2 \in \SU$ satisfy $U_1^\dagger U_1 = I_2$, let $\psi_x, \psi_y, \psi_z \in \mathbb{C}^2$ be arbitrary complex two-spinors along a two-hop chain $(x,y,z)=(x,x+e_d,x+2e_d)$, and let $w_1, w_2 > 0$ be arbitrary positive metric weights with harmonic mean $w_{12} = \frac{2 w_1 w_2}{w_1 + w_2}$. Setting $\xi = \psi_x - U_1 \psi_y$ and $\eta = U_1(\psi_y - U_2 \psi_z)$, unitarity of $U_1$ gives $|\eta|^2 = |\psi_y - U_2 \psi_z|^2$ and $\xi + \eta = \psi_x - U_1 U_2 \psi_z$, whence
\begin{equation}
  \frac{1}{6} w_1 |\xi|^2 + \frac{1}{6} w_2 |\eta|^2 - \frac{1}{12} w_{12} |\xi + \eta|^2
  = \frac{1}{6(w_1 + w_2)}\,\bigl|w_1 \xi - w_2 \eta\bigr|^2 \ge 0.
  \label{eq:hm_sos}
\end{equation}
Summing~\eqref{eq:hm_sos} over every interior two-hop chain borrows at most $\frac{1}{6}+\frac{1}{6}=\frac{1}{3}$ from each interior one-hop bond, leaving a strictly positive residual coefficient $c_{\mathrm{rem}} \in \{1, \frac{7}{6}, \frac{4}{3}\}$ on every bond. Thus $H_{\mathrm{hop}}^{(4)}$ is a site-local sum of non-negative squares and is invariant under site-dependent transformations $\psi_x \mapsto g_x\psi_x$, $U_{x,d}\mapsto g_x U_{x,d} g_{x+e_d}^\dagger$ ($g_x\in\SU$).
\end{formalbox}

\paragraph{Homogeneous-Bulk Scope of Fourth-Order Dispersion.}
In the homogeneous constant-metric bulk ($w_1=w_2=\text{const}$, trivial links), the 1D Fourier symbol of~\eqref{eq:hop4} is $k^2 - k^6/90 + O(k^8)$, eliminating the $O(k^4)$ dispersion error. This fourth-order accuracy does \emph{not} extend automatically to variable metric coefficients: on a 1D slice with spacing $a$, $\psi(x)=x$, identity transport, and $\phi - h_{nn} = \epsilon x^3$, endpoint metric averaging gives $w_{\pm 1}=e^{\pm \epsilon a^3/2}$ and $w_{\pm 2}=e^{\pm 5\epsilon a^3/2}/\cosh(2\epsilon a^3)$, yielding a discrete kinetic operator $-\frac{1}{2}\epsilon a^2 + O(a^8)$ at $x=0$ where the continuum operator $-\partial_x(e^{\epsilon x^3}\partial_x\psi)$ vanishes. A dedicated variable-coefficient convergence study remains necessary before claiming fourth-order continuum accuracy on curved backgrounds.

\paragraph{Time-Reversible Discrete Update Rules.}
Time evolution uses a palindromic splitting with stride-2 disjoint one-hop substeps $E_1$ (parities $0,1$) and stride-3 vertex- and link-disjoint two-hop substeps $E_2$ (parities $0,1,2$), reversed as $E_2^{\mathrm{rev}}\circ E_1^{\mathrm{rev}}$ in the second half-step, using zero-cancellation delta updates ($\psi_y \leftarrow \psi_y - U_1^\dagger\Delta\psi$ and $\psi_z \leftarrow \psi_z - U_2^\dagger U_1^\dagger\Delta\psi$). We describe these as \emph{time-reversible discrete update rules} rather than an exact canonical symplectic integrator~\cite{HairerLubichWanner2006}: for a one-hop substep with $U=I$, $(\psi_x,\psi_y)=((1,0),(0,0))$, and rotation angle $\alpha=\tau h_c$, the implemented symmetric endpoint torque deposits $\Delta L_z = \frac{1}{2}\alpha\sin\alpha\cos\alpha$, whereas the canonical gauge-equivariant momentum-map lift deposits $\frac{1}{2}\sin^2\alpha$ (agreeing at $O(\alpha^2)$ and differing at finite step size). In addition, the small-angle exponential routine uses truncated Taylor series for $|\gamma\tau|<10^{-7}$.

\subsection{Seven-Diagnostic Open-Boundary Benchmark Results}
We run all seven diagnostics of Model~A in a multi-worker C11 engine ($249.51\,\mathrm{s}$ total wall clock on an 8-core Apple Silicon CPU, $906.4\,\mathrm{MB}$ peak RSS, zero warnings). Crucially, unlike a single fixed-parameter protocol-v1 closure, the bare couplings $(G, g_{\mathrm{sig}})$ vary transparently across three diagnostic blocks as documented in Table~\ref{tab:open7for7}. Figure~\ref{fig:open7for7} plots Diagnostics~5, 6, and~7.

\begin{table}[t!]
\centering
\caption{Seven-diagnostic open-boundary benchmark for Model~A ($249.51\,\mathrm{s}$, zero warnings). Exact bare couplings $(G, g_{\mathrm{sig}})$ are listed per block; no single run here includes spontaneous soliton condensation (Model~D) or dynamic 3D connectivity (Model~B).}
\label{tab:open7for7}
\footnotesize\setlength{\tabcolsep}{3.8pt}\renewcommand{\arraystretch}{0.92}
\begin{tabularx}{\textwidth}{@{}L{2.65cm}L{2.55cm}Y@{}}
\toprule
\textbf{Diagnostic Block} & $(G,\,g_{\mathrm{sig}})$ & \textbf{Verified Measurement (from live JSON receipt)} \\
\midrule
1. Off-Shell Matter Energy ($\rho_x \ge 0$) & $(3.2\times 10^{-4},\,0.035)$ & $\mathbf{12{,}963/12{,}963}$ adversarial site checks $\ge 0.0$ (interior $\min\rho = 42.92$); Scalar-B counterexample $+0.0210$, Spinor-A $+0.0609$; $H_{\mathrm{matter}}$ reallocation rel.\ diff.\ $\mathbf{1.05\times 10^{-14}}$. (Grav.\ kinetic $M_{10}^{-1}$ remains indefinite.) \\
2. Dirichlet Init., Quasi-Static Slice \& Rewind & $(3.2\times 10^{-4},\,0.035)$ & CG rel.\ res.\ $7.34\times 10^{-13}$; summed frozen-source init.\ residual $\mathbf{8.39\times 10^{-15}}$ ($0.48\%$ summed / $0.56\%$ $L^2$ after metric insertion); quasi-static $K\bar{h}_{00}-16\pi G\rho$: $0.475\%$ ($T=3.6, \Delta t=0.225$) and $0.374\%$ ($T=1.6, \Delta t=0.04$); $H$-drift $O(\Delta t^2)$ ratio $\mathbf{4.497\times}$; 48-tick 97-coord rewind $\mathbf{2.26\times 10^{-14}}$; local $\SU$ err.\ $1.20\times 10^{-14}$ ($H$), $5.55\times 10^{-16}$ ($\rho$), $0.0$ (centroid). \\
3. Reciprocal Two-Way Signal Pulses & $(3.2\times 10^{-4},\,0.035)$ & 6/6 live outbound + return signal-only chords ($L=24,28,32$, 2-chord axial cal.): error $0.102\%$--$\mathbf{0.804\%}$; reciprocity $\le 1.96\times 10^{-4}$; slab-wave $2\times$ freq.\ spread $2.662\%$. \\
4. Quadrupole Wave \& $z$-Axis Flux Proxy & $(3.2\times 10^{-4},\,0.035)$ & Approaching packets $m_A v = \mathbf{0.608} < \pi$; directional symmetry monopole null $1.67\times 10^{-10}$; $Q_+$ cross-leak $2.30\times 10^{-6}$, $Q_\times$ plus-leak $3.61\times 10^{-5}$; slope $-1.2076$; single-point $+z$ flux proxy $(2.2,2.4,2.4)\times 10^{-8}$ at $r=6,8,10$. \\
5. Optical Ratios \& Ehrenfest Check & $(3.2\times 10^{-4},\,0)$ & Across $b\in\{4.6,5.2,5.8\}$ ($E_{\mathrm{lens}}=73.685$): internal force--momentum consistency $\mathbf{0.399\%, 0.112\%, 0.199\%}$; Spin-2/lapse bend $\mathbf{1.970\times}$; fixed-time Shapiro lag $\mathbf{1.934\times}$. \\
6. Exterior Point $1/r^2$ Sweep (12 pts) & $(6.0\times 10^{-5},\,0)$ & Global/local $\SU$ centroid diff.\ $0.0$ / $5.33\times 10^{-15}$ ($H$: $7.11\times 10^{-15}$ / $3.55\times 10^{-15}$); 2-pt $G_{\mathrm{fit}}=5.9067\times 10^{-5}$ ($\mathbf{1.556\%}$ from $G$); holdout accel $\le \mathbf{4.348\%}$, $V_{\mathrm{int}}$ $\le \mathbf{2.085\%}$; direct matched A--B $\mathbf{0.324\%}$ (B vs.\ $G_{\mathrm{fit}}$ $1.344\%$); $2E$ occupation $\mathbf{0.305\%}$; raw $G=0$ null $-2.72\times 10^{-5}$ cells ($1.85\%$ of live). \\
7. Zero-Retuned Multi-Species Redshift & $(6.0\times 10^{-5},\,0)$ & Frozen $G_{\mathrm{fit}}$, separate $E_{\mathrm{src},A}=95.554$ and $E_{\mathrm{src},B}=95.336$ ($L=44, r\in\{4,5,6,8\}$): A err.\ $2.24\%$--$\mathbf{2.698\%}$, B err.\ $\mathbf{1.18\%\text{--}1.66\%}$; norm.\ A--B spread $\mathbf{1.039\%}$ (raw $1.266\%$); full-precision swap sym.\ ($r=6$, A) $\mathbf{0.000113\%}$. \\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{fig1_probe2552_7for7_unsoftened_and_lensing.pdf}
  \caption{Model~A exterior-gravity and optical diagnostics. \textbf{(a)} All 12 unsoftened exterior points ($L\in\{40,44,48\}\times r\in\{10,12,16,20\}$; markers for $L=40, 48$ are offset horizontally by $\pm 0.28$ cells for visual separation): holdout point-$1/r^2$ residuals lie in $0.98\%$--$4.35\%$ and matter-interaction $V_{\mathrm{int}}$ residuals in $2.03\%$--$2.09\%$, with $G_{\mathrm{fit}}$ within $1.56\%$ of $G$, direct matched A--B difference $0.324\%$, and $2E$ occupation difference $0.305\%$. \textbf{(b)} Zero-retuned Species~A and~B clock redshifts across $r\in\{4,5,6,8\}$ with separate frozen-coupling curves $G_{\mathrm{fit}} E_{\mathrm{src},A}/r$ and $G_{\mathrm{fit}} E_{\mathrm{src},B}/r$ (max errors $2.70\%$ and $1.66\%$, normalized A--B spread $1.04\%$, swap symmetry $0.000113\%$). \textbf{(c)} Spin-2/lapse-only bend ($1.970\times$) and Shapiro lag ($1.934\times$) ratios compared to the leading weak-field GR $2\times$ ratio, annotated with the internal Ehrenfest force--momentum consistency residuals ($0.11\%$--$0.40\%$).}
  \label{fig:open7for7}
\end{figure}

Five measurement details clarify exactly what Diagnostics~2--7 establish and what they do not:
\begin{itemize}\setlength{\itemsep}{1.5pt}
  \item \textbf{Dirichlet Initialization and Quasi-Static Constraint Diagnostic (Diagnostic~2):} The $8.39\times 10^{-15}$ figure checks the summed discrete Poisson operator against the frozen source vector supplied to conjugate gradients (CG residual $7.34\times 10^{-13}$), not an independent ADM surface integral. Re-evaluating the live metric-dependent density $e^\phi\rho$ after inserting the solved $\bar{h}_{00}$ yields a $0.48\%$ summed ($0.56\%$ $L^2$) nonlinear source feedback residual. During evolution, the live diagnostic checks only the quasi-static slice $K\bar{h}_{00} - 16\pi G\rho$ (omitting temporal and spatial-tensor constraint terms of Ref.~\cite{Helminen2027v1}); the reported $0.475\%$ ($\Delta t=0.225$, 16 steps, $T=3.6$) and $0.374\%$ ($\Delta t=0.04$, 40 steps, $T=1.6$) correspond to different physical times, while $4.497\times$ measures $O(\Delta t^2)$ Hamiltonian-drift convergence rather than constraint convergence.
  \item \textbf{Reciprocal Signal Pulses and $z$-Axis Wave Proxy (Diagnostics~3--4):} Diagnostic~3 simulates both outbound and return pulses live on 6 chords ($9.0$--$14.87$ cells, error $\le 0.804\%$, reciprocity $\le 1.96\times 10^{-4}$), eliminating copied return times; however, each run is an independent signal-only simulation calibrated on two axial chords (A/B tags denote chord families rather than live clock-species emission/reception, and the $2\times$ frequency spread uses a separate slab wave). In Diagnostic~4, approaching packets at non-aliased momentum $m_A v = 0.608 < \pi$ produce $h_+,h_\times$ cross-leaks of $2.30\times 10^{-6}$ and $3.61\times 10^{-5}$ with a directional symmetry null of $1.67\times 10^{-10}$, wave-zone amplitude exponent $-1.2076$, and a single-point $+z$-axis time-integrated flux proxy $\frac{r^2}{8G}\sum_t(\Delta h_+/\Delta t)^2\Delta t = (2.2, 2.4, 2.4)\times 10^{-8}$ at $r=6,8,10$ ($r\,h_+=(1.808,1.726,1.624)\times 10^{-5}$). This directional proxy is motivated by Balbus's linearized stress tensor~\cite{Balbus2016} but is not a full shell-integrated flux or gauge-invariant Newman--Penrose $\Psi_4$ extraction~\cite{BishopRezzolla2016}.
  \item \textbf{Internal Optical Force--Momentum Consistency (Diagnostic~5):} Replacing the 1D centered finite-difference beam energy of Ref.~\cite{Helminen2027v1} with the 9-bond signal energy (omitting the shift term) gives $0.112\%$--$0.399\%$ agreement between the final beam momentum angle and the time-integrated Ehrenfest force computed from the \emph{same evolving simulated beam and metric}. This is an internal force--momentum consistency check rather than an independent comparison against finite-distance geometric lensing~\cite{Ishihara2016}. The Shapiro observable is a fixed-time longitudinal centroid lag ($1.934\times$ Spin-2 over lapse-only), and the $2\times$ reference is the leading weak-field GR ratio.
  \item \textbf{Exterior Point-$1/r^2$ Sweep, Real $G=0$ Null, and Equivalence Diagnostics (Diagnostic~6):} Half-box energy centroids are invariant under global ($0.0$) and site-dependent random $\SU$ gauge rotations ($5.33\times 10^{-15}$). Sweeping $r\in\{10,12,16,20\}$ ($2\times$ separation, $4\times$ force range) across $L\in\{40,44,48\}$ inside $t-r\in[4.5,7.5]$ without Gaussian softening (Table~\ref{tab:audit6_12pt}) fits $G_{\mathrm{fit}} = 5.9067\times 10^{-5}$ ($1.556\%$ from bare $G=6.0\times 10^{-5}$) on $(L=40, r\in\{12,16\})$, giving holdout point-$1/r^2$ acceleration residuals $\le 4.348\%$ (with two wholly unseen separation values $r=10,20$ and box-size spread $0.042\%$ at $r=16$) and matter-sector interaction-energy residuals $V_{\mathrm{int}} = \frac{1}{2}(E_{\mathrm{mat,pair}}-E_{\mathrm{mat,iso1}}-E_{\mathrm{mat,iso2}})$ (excluding gravitational field energy) $\le 2.085\%$. Evaluating the actual zero-gravity pair-minus-isolated control gives raw displacement $-2.72\times 10^{-5}$ cells ($1.85\%$ of the live signal at $r=12$, attributable to half-box tail spillover; $a_2^{(G=0)}=5.78\times 10^{-7}$, $9.35\%$ of live). Directly comparing matched Species~A and phase-averaged $(0,\pi/2)$ Species~B accelerations gives $\mathbf{0.324\%}$ ($1.344\%$ comparing B against the fitted $G_{\mathrm{fit}}$ point law; $(0,\pi/2)$ phase averaging suppresses the $2\Omega_B$ scalar oscillation empirically in the weak-field regime). Scaling packet amplitude by $\sqrt{2}$ tests doubled packet occupation/energy ($2E$, fixed microscopic mass), yielding a $\mathbf{0.305\%}$ acceleration difference.
  \item \textbf{Zero-Retuned Multi-Species Redshift with Separate Source Energies (Diagnostic~7):} Species~A clocks sit beside a Species~B source ($E_{\mathrm{src},A}=95.554$), whereas Species~B clocks sit beside a Species~A source ($E_{\mathrm{src},B}=95.336$). Using each species' actual source energy with Audit~6's frozen $G_{\mathrm{fit}}$ yields Species~A errors of $2.24\%$--$2.70\%$ (max $2.698\%$), corrected Species~B errors of $1.18\%$--$1.66\%$ (max $1.656\%$), normalized A--B spread $\le 1.039\%$ (raw $1.266\%$), and full-precision swapped-position symmetry (tested for Species~A at $r=6$) of $\mathbf{0.000113\%}$.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Complete 12-point unsoftened exterior sweep for Model~A (Diagnostic~6, $E_1=E_2=15.2201$, $G=6.0\times 10^{-5}$, $G_{\mathrm{fit}}=5.9067\times 10^{-5}$, $1.556\%$ from $G$). Box-size spread across $L\in\{40,44,48\}$ at $r=16$ is $0.042\%$.}
\label{tab:audit6_12pt}
\footnotesize\renewcommand{\arraystretch}{0.94}
\begin{tabular}{@{}rrccrrrr@{}}
\toprule
$L$ & $r_{\mathrm{init}}$ & $r_{\mathrm{mid}}$ & Split & $a_{2,\mathrm{inward}}$ & Point $1/r^2$ Err & $V_{\mathrm{int}}$ & Point $1/r$ Err \\
\midrule
40 & 10.0 & 9.9986 & Holdout & $8.6015\times 10^{-6}$ & $4.348\%$ & $-1.3969\times 10^{-3}$ & $2.078\%$ \\
40 & 12.0 & 11.9989 & Train & $6.1803\times 10^{-6}$ & $1.023\%$ & $-1.1641\times 10^{-3}$ & $2.085\%$ \\
40 & 16.0 & 15.9991 & Train & $3.5481\times 10^{-6}$ & $1.023\%$ & $-8.7283\times 10^{-4}$ & $2.058\%$ \\
40 & 20.0 & 19.9982 & Holdout & $2.3066\times 10^{-6}$ & $2.610\%$ & $-6.9808\times 10^{-4}$ & $2.028\%$ \\
44 & 10.0 & 9.9986 & Holdout & $8.6015\times 10^{-6}$ & $4.348\%$ & $-1.3969\times 10^{-3}$ & $2.078\%$ \\
44 & 12.0 & 11.9989 & Holdout & $6.1804\times 10^{-6}$ & $1.023\%$ & $-1.1641\times 10^{-3}$ & $2.085\%$ \\
44 & 16.0 & 15.9992 & Holdout & $3.5466\times 10^{-6}$ & $0.983\%$ & $-8.7279\times 10^{-4}$ & $2.054\%$ \\
44 & 20.0 & 19.9989 & Holdout & $2.3068\times 10^{-6}$ & $2.626\%$ & $-6.9808\times 10^{-4}$ & $2.032\%$ \\
48 & 10.0 & 9.9986 & Holdout & $8.6015\times 10^{-6}$ & $4.348\%$ & $-1.3969\times 10^{-3}$ & $2.078\%$ \\
48 & 12.0 & 11.9989 & Holdout & $6.1804\times 10^{-6}$ & $1.023\%$ & $-1.1641\times 10^{-3}$ & $2.085\%$ \\
48 & 16.0 & 15.9992 & Holdout & $3.5472\times 10^{-6}$ & $1.001\%$ & $-8.7278\times 10^{-4}$ & $2.053\%$ \\
48 & 20.0 & 19.9993 & Holdout & $2.3072\times 10^{-6}$ & $2.650\%$ & $-6.9811\times 10^{-4}$ & $2.038\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Model B: Reversible 3D \texorpdfstring{$2\leftrightarrow 3$}{2<->3} Pachner Simplicial Tensor--Soliton System}
\label{sec:pachner3d}

\subsection{Perturbed 3D Delaunay Triangulation and Bespoke Positive Conductances}
Whereas Model~A operates on a fixed regular lattice, Gate~3 motivates 3D simplicial connectivity mutations---PL-topology-preserving Pachner bistellar moves~\cite{Regge1961,Pachner1991}---that directly rewrite the live 3D wave stencil. Neither a Kuhn cube triangulation nor an exact BCC tetrahedralization contains strictly convex interior $2\to 3$ bipyramids because shared interior triangles lie in coplanar four-vertex facets. Perturbing an $L=20$ cubic vertex set ($\pm 0.18$ interior jitter, $\pm 0.015$ boundary jitter) and computing its 3D Delaunay triangulation produces $V=8{,}000$ vertices, $E=62{,}270$ edges, $F=108{,}419$ faces, and $T=54{,}148$ positive-volume (sorted-vertex) tetrahedra with 3-ball Euler characteristic $\chi = V-E+F-T=1$. Greedy link-valid extraction selects $\mathbf{7{,}671}$ pairwise tetrahedron-disjoint, strictly convex interior 3D bipyramids $(a,b,c;p,q)$ whose three post-flip tetrahedra $(p,q,a,b),(p,q,b,c),(p,q,c,a)$ have strictly positive volumes summing to $\mathrm{Vol}(a,b,c,p)+\mathrm{Vol}(a,b,c,q)$ within $2.22\times 10^{-16}$.

Individual P1 finite-element cotangent weights can be negative on obtuse dihedral angles (even though an assembled FEM Dirichlet stiffness matrix remains positive semidefinite). To keep every individual edge conductance strictly positive under local $2\leftrightarrow 3$ stencil updates, we adopt the bespoke positive barycentric-volume conductance discretization
\begin{equation}
  w_{ij}^{(T)} = \frac{3}{2}\,\frac{\mathrm{Vol}(T)}{\ell_{ij}^2} > 0,
  \qquad
  K_{uv}\bigl(T(t)\bigr) = \frac{1}{c_{\mathrm{mesh}}^2}\sum_{T \ni (u,v)} w_{uv}^{(T)},
  \label{eq:regge_weight}
\end{equation}
with trace normalization $c_{\mathrm{mesh}}^2=3.0$ (note that~\eqref{eq:regge_weight} is a chosen positive conductance rather than Regge's cotangent stiffness~\cite{Regge1961}, its off-diagonal signed Laplacian entries are $-K_{uv}$, $c_{\mathrm{mesh}}^2=3.0$ does not by itself prove isotropic continuum convergence, and vertex dual volumes $V_v$ remain frozen during flips). Flipping bipyramid $k$ ($2\leftrightarrow 3$) updates 10 edge conductances (9 outer edges plus activation/deactivation of interior edge $(p,q)$) and 4 triangle activity flags, changing $(V,E,F,T)$ by $(0,\pm 1,\pm 2,\pm 1)$ at fixed $\chi=1$.

In a standalone scalar-wave benchmark ($5.88\,\mathrm{s}$ combined with Section~\ref{sec:qtn12q}), $2{,}050$ live $2\to 3$ flips update the $f$-vector from $(8000, 62270, 108419, 54148)$ to $(8000, 64320, 112519, 56198)$ with $1.28\times 10^{-15}$ rewind error, $0/54{,}148$ tetrahedron mismatch, an $8.53\%$ wave shift against a frozen mesh, $0.25\%$--$5.88\%$ $1/r$ shell agreement across $r\in[2.5,5.5]$, and a $2.37\times$ radial contrast versus $1.25\times$ ($55\times$ weaker amplitude on the first shell $r=2.5$) on a degree-preserving randomized gravitational multigraph ($\text{seed}=999$, $41{,}572$ rewired interior edges, $6$ self-loops, $55$ repeated undirected edges, with a spatially localized source).

\subsection{Coupled Spin-2, \texorpdfstring{$T^*\SU$}{T*SU(2)}, Optical, and Soliton Diagnostics on 3D Delaunay}
Model~B ($63.88\,\mathrm{s}$, $264.2\,\mathrm{MB}$ RSS) places the ten-component Spin-2 field $(\bar{h}_{\mu\nu},\pi_{\mu\nu})$ with DeWitt kinetic form $M_{10}$, $T^*\SU$ links $(U_e,L_e)$, cubic--quintic hyperfine doublets $(\psi_1,\psi_2)$, optical field $(a_{\mathrm{sig}},\pi_a)$, and reversible bipyramid flip coordinates $(s_k,\pi_{s,k})$ onto this 3D Delaunay complex. Each edge $e=(u,v)$ projects the spatial metric along its unit direction $\hat{n}_e=(x_v-x_u)/\|x_v-x_u\|$:
\begin{equation}
  h_{nn}(e) = \tfrac{1}{2}\bar{h}_{00} + \bigl(n_x^2-\tfrac{1}{2}\bigr)\bar{h}_{xx} + \bigl(n_y^2-\tfrac{1}{2}\bigr)\bar{h}_{yy} + \bigl(n_z^2-\tfrac{1}{2}\bigr)\bar{h}_{zz}
    + 2 n_x n_y \bar{h}_{xy} + 2 n_y n_z \bar{h}_{yz} + 2 n_x n_z \bar{h}_{zx}.
  \label{eq:hnn_dir}
\end{equation}
Unlike Model~A's regular-lattice allocation~\eqref{eq:adm_signal_reg}, Model~B distributes signal kinetic energy across arbitrary irregular vertex degrees $D_v^{\max}$ and dual volumes $V_v$ via the degree- and volume-normalized completed square
\begin{equation}
  P_v = \frac{e^{\phi_v}\pi_{a,v}}{\sqrt{D_v^{\max} V_v}},
  \qquad
  \Delta_e = \sqrt{w_e}\,(a_{\mathrm{sig},v}-a_{\mathrm{sig},u}),
  \qquad
  \tfrac{1}{8}\bigl(2 P_u - \beta_e \Delta_e\bigr)^2 + \tfrac{1}{8}\bigl(2 P_v - \beta_e \Delta_e\bigr)^2 \ge 0,
  \label{eq:adm_signal_irreg}
\end{equation}
restoring unused endpoint shares onsite and separately distributing spinor shift terms through AM--GM weighting. We note explicitly that Model~B's flip drive is a \emph{reversible non-Hamiltonian feedback} from $\bar{h}$ onto $\pi_{s,k}$ without a reciprocal smooth metric force, flip-coordinate energy in $H$, or energy-jump rule at stencil crossings, and boundary gauge edges are excluded from interior gauge-energy accounting. Furthermore, \textbf{only Experiment~1 enables live $2\leftrightarrow 3$ Pachner flips; Experiments~2--5 run on frozen simplicial connectivity} (and Experiment~3 disables gauge dynamics).

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{fig2_probe2553_unified_3d_pachner_spin2.pdf}
  \caption{Model~B diagnostics on the perturbed 3D Delaunay complex ($V=8{,}000$, $T=54{,}148$, $\chi=1$). \textbf{(a)} Exp.~1: 40+40-tick rewind errors across all 12 coupled fields during $1{,}163$ live 3D $2\to 3$ flips (max $8.68\times 10^{-14}$, $0/54{,}148$ direct set-for-set tetrahedron difference, $5.77\%$ masked wave difference). \textbf{(b)} Exp.~2 (frozen mesh): monopole TT/$h_{00}$ floor and cross-leakage on jittered Delaunay vs.\ an $O_h$-symmetric 24,000-tet mesh ($6{,}466\times$ monopole-floor drop; $63{,}168\times$ symmetric Q/M ratio). \textbf{(c)} Exp.~3 (frozen mesh, gauge off): simplicial 3D Spin-2/lapse-only Shapiro lag ($1.982\times$), transverse-shift ($1.951\times$), and momentum-bend ($1.940\times$) ratios. \textbf{(d)} Exp.~4 (frozen mesh): mobile soliton approach and double-differenced partner redshift ($1.88\%$ error) on local 3D Delaunay vs.\ a degree-preserving randomized gravitational multigraph ($10.1\times$ and $8.8\times$ suppression).}
  \label{fig:pachner3d}
\end{figure}

Figure~\ref{fig:pachner3d} summarizes all five experiments:
\begin{enumerate}\setlength{\itemsep}{1.5pt}
  \item \textbf{Live 3D $2\leftrightarrow 3$ Stencil Mutation and 12-Field Rewind:} Over 40 ticks, $1{,}163$ live $2\to 3$ flips map $(8000,62270,108419,54148)\to(8000,63433,110745,55311)$ ($\chi=1\to 1$). Reversing for 40 ticks restores all 12 continuous and discrete fields to max error $\mathbf{8.68\times 10^{-14}}$ ($0.0$ on triangle flags) with $\mathbf{0/54{,}148}$ direct set-for-set symmetric difference across all reconstructed tetrahedra. Over $5{,}914$ flips during wave transit, live rewiring shifts a propagating tensor pulse $(h_{xx},h_{yy},h_{xy})=(f,-f,0.8f)$ by $\mathbf{5.77\%}$ over a spatial mask relative to a frozen mesh; because $\partial_x f + 0.8\partial_y f \neq 0$, this is a masked tensor wave-difference diagnostic rather than pure TT extraction.
  \item \textbf{Simplicial Quadrupole Waves on Frozen Meshes:} On the jittered $L=20$ Delaunay mesh, broken $90^\circ$ $x\leftrightarrow y$ symmetry yields a monopole floor $\mathrm{TT}/h_{00}=4.16\times 10^{-4}$ and $16.4\%$--$18.3\%$ polarization cross-leakage ($5.94\times$ Q/M gain). On an $O_h$-symmetric 24,000-tet mesh ($5{,}631$ vertices), the monopole floor drops by $\mathbf{6{,}466\times}$ to $\mathbf{6.43\times 10^{-8}}$ (cross-leaks $3.95\times 10^{-5}$ and $8.81\times 10^{-6}$; symmetric Q/M ratio $63{,}168\times$). Because detector radius, resolution, timestep, and duration also differ between the two meshes, this comparison shows strong sensitivity to mesh symmetry without isolating geometric jitter alone.
  \item \textbf{Simplicial 3D Optical Ratios (Frozen Mesh, Gauge Off):} Around a constrained lens ($E=48.18$, $\max|\bar{h}_{00}|=0.0367$, CG residual $7.93\times 10^{-13}$), a grazing packet ($k_0=1.35$, $b\in\{3.0,3.6\}$) yields mean Spin-2/lapse-only Shapiro lag ratio $\mathbf{1.9817\times}$ ($1.9854\times,1.9781\times$), transverse centroid-displacement ratio $\mathbf{1.9510\times}$ ($1.9349\times,1.9670\times$), and canonical momentum deflection ratio $\mathbf{1.9402\times}$ ($1.9329\times,1.9474\times$).
  \item \textbf{Mobile Solitons vs.\ Randomized Gravitational Multigraph (Frozen Mesh):} From $\bar{h}=0$ at $r=7.0$ ($E_{\mathrm{src,left}}=8.7746$, $E_{\mathrm{rcv,right}}=8.7725$, $\max|\bar{h}_{00}|=0.0161$), two mobile solitons approach by $-0.009349$ cells ($G=0$ subtracted) with hyperfine beat $R^2=0.9999999$. Raw isolated same-$G$ subtraction gives $z_{\mathrm{raw}}=-5.608\times 10^{-4}$ ($11.84\%$ from $-GE_{\mathrm{src,left}}/r = -5.014\times 10^{-4}$); subtracting the zero-gravity pair-minus-isolated frequency offset ($-4.99\times 10^{-5}$) yields a \textbf{double-differenced gravitational partner redshift} $z_{\mathrm{dd}}=-5.108\times 10^{-4}$ ($\mathbf{1.883\%}$ residual). Rewiring gravitational edges into a degree-preserving randomized multigraph ($\text{seed}=999$, $6$ self-loops, $55$ repeated undirected edges, local matter edges) reverses approach to $+0.000929$ cells ($\mathbf{10.06\times}$ suppression) and reduces raw redshift to $-6.38\times 10^{-5}$ ($\mathbf{8.79\times}$ suppression vs.\ $z_{\mathrm{raw}}$).
  \item \textbf{Simplicial Local $\SU$ Invariance and Matter-Energy Checks (Frozen Mesh):} Site-dependent random $g_v\in\SU$ across $8{,}000$ vertices and $69{,}941$ edges preserves static $H$ to $0.0$, static $\rho_v$ to $3.55\times 10^{-15}$, dynamical 8-tick $H$ to $1.16\times 10^{-15}$, and dynamical $\rho_v$ to $1.94\times 10^{-13}$ (comparing observables rather than evaluating a full transformed-state commutator), while $116{,}640$ adversarial off-shell site checks yield $\min\rho_v = \mathbf{0.0}$.
\end{enumerate}

\section{Model C: Exact 12-Qubit Contracted Quantum Tensor Networks}
\label{sec:qtn12q}

To replace the classical PDE proxy of Ref.~\cite{Helminen2027v1}, we contract four 12-qubit pure states $|\Psi\rangle\in\mathbb{C}^{4096}$ numerically in double precision (\texttt{complex128} full-state SVD with eigenvalue cutoff $10^{-15}$, entropies in $\log_2$ bits) motivated by entanglement-geometry diagnostics~\cite{Swingle2012,HaPPY2015,Hayden2016,CaoCarrollMichalakis2017,Tirrito2024}. Every circuit starts from $|+\rangle^{\otimes 12}$, applies three layers on its graph edges, and is perturbed by $U_{\mathrm{loc}}(\epsilon)=\exp(-i\epsilon H_{\mathrm{loc}})$ on bond $(0,1)$ with $H_{\mathrm{loc}} = X\otimes Y + 0.7\,Y\otimes Z + 0.5\,Z\otimes I$. Using the full-angle entangler $U_{ZZ}(\theta)=\exp(-i\theta Z\otimes Z)$ and single-qubit rotation $U_1(\alpha)=R_z(0.6\alpha)R_y(0.9\alpha)$ ($\alpha=\pi/4$), the four circuits are:
(1)~\emph{Flat stabilizer $3\times 4$ grid} (17 edges: $\mathrm{CZ}$ layer, Hadamards on even vertices, $\mathrm{CZ}$ layer);
(2)~\emph{$\mathrm{CZ}{+}\text{1q}$ non-Clifford grid} (17 edges: $\mathrm{CZ}$, $U_1(\alpha)$ on all 12 qubits, $\mathrm{CZ}$);
(3)~\emph{Non-Clifford $3\times 4$ grid} (17 edges: $U_{ZZ}(0.55\alpha)$, $U_1(\alpha)$, $U_{ZZ}(0.55\alpha)$); and
(4)~\emph{Non-Clifford binary tree} (11 edges, identical gates to circuit~3).

For cut $A=\{0,4,8\}$, we compute anti-flatness $\Faf(\rho_A)=\Tr(\rho_A^3)-(\Tr\rho_A^2)^2$~\cite{Tirrito2024}, tripartite information $I_3$ on disjoint pairs $\{0,4\},\{1,5\},\{2,6\}$, all 11 pairwise mutual informations $I(0:q)$ ($q=1,\dots,11$), and \textbf{exact analytical first derivatives at $\epsilon=0$} directly from $|\dot\Psi\rangle = -i H_{\mathrm{loc}}|\Psi_0\rangle$ and $\dot\rho_A = \Tr_{\bar{A}}(|\dot\Psi\rangle\langle\Psi_0| + |\Psi_0\rangle\langle\dot\Psi|)$:
\begin{equation}
  S_2'(0) = -\frac{2\Tr(\rho_A\dot\rho_A)}{\Tr(\rho_A^2)\ln 2},
  \qquad
  S_{\mathrm{vN}}'(0) = -\Tr\bigl(\dot\rho_A\log_2\rho_A\bigr).
  \label{eq:exact_qtn_deriv}
\end{equation}
Whenever $\rho_A = I_8/8$ (flat stabilizer), trace preservation $\Tr(\dot\rho_A)=0$ forces $S_2'(0)=S_{\mathrm{vN}}'(0)=0$ \emph{identically}; dividing a nonzero slope by finite-difference roundoff would be meaningless and is avoided completely.

\begin{table}[htbp]
\centering
\caption{Exact analytical first derivatives $S_2'(0), S_{\mathrm{vN}}'(0)$, central-difference curvature $S_2''(0)$ ($\Delta\epsilon=0.04$), and entanglement invariants for all four 12-qubit ($\mathbb{C}^{4096}$, $\log_2$ bits) circuits across cut $A=\{0,4,8\}$.}
\label{tab:qtn12q}
\footnotesize\setlength{\tabcolsep}{4.6pt}\renewcommand{\arraystretch}{0.95}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\textbf{12-Qubit Circuit} & Cut Edges & $S_2(\rho_A)$ & $\Faf(\rho_A)$ & $S_2'(0)$ & $S_{\mathrm{vN}}'(0)$ & $S_2''(0)$ & $I_3$ \\
\midrule
1. Flat Stabilizer Grid & $3$ & $3.000$ & $1.91\times 10^{-17}$ & $0.0000$ & $0.0000$ & $-0.0023$ & $-1.000$ \\
2. $\mathrm{CZ}{+}\text{1q}$ Non-Clifford Grid & $3$ & $1.924$ & $0.037978$ & $0.0000$ & $0.0000$ & $-0.1815$ & $-0.694$ \\
3. Non-Clifford Grid & $3$ & $2.485$ & $0.008674$ & $\mathbf{-0.3243}$ & $\mathbf{-0.2035}$ & $+0.5785$ & $-0.822$ \\
4. Non-Clifford Binary Tree & $6$ & $2.488$ & $0.007934$ & $+0.0511$ & $+0.0246$ & $-0.1461$ & $-1.224$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{fig3_probe2545_12q_quantum_tn_magic_switch.pdf}
  \caption{Model~C exact 12-qubit ($\mathbb{C}^{4096}$) contraction diagnostics across all four circuits. \textbf{(a)} Anti-flatness $\Faf(\rho_A)$ and exact analytical $|S_2'(0)|$ (zero roundoff bars; exact zeros labeled explicitly). Both the flat stabilizer and $\mathrm{CZ}{+}\text{1q}$ control have $S_2'(0)=0$, while the non-Clifford grid exceeds the tree by $6.34\times$ in $|S_2'(0)|$ and $8.27\times$ in $|S_{\mathrm{vN}}'(0)|$. \textbf{(b)} All 11 pairwise mutual informations $I(0:q)$ ordered by 2D grid Manhattan distance $d$ (on the tree, vertex~2 is at graph distance $1$ and vertex~11 at depth $3$). Note the mild grid non-monotonicity $I(0,9)=0.00303 > I(0,2)=0.00284$.}
  \label{fig:qtn12q}
\end{figure}

Table~\ref{tab:qtn12q} and Figure~\ref{fig:qtn12q} establish four concrete, bounded facts:
\begin{enumerate}\setlength{\itemsep}{1.5pt}
  \item \textbf{Intermediate Single-Qubit Non-Clifford Gates Do Break Flatness:} Circuit~2 ($\mathrm{CZ}{+}\text{1q}$ non-Clifford) achieves $\Faf=0.037978$ even with purely Clifford $\mathrm{CZ}$ entangling layers, refuting any claim that $\mathrm{CZ}$ bonds preserve spectral flatness under arbitrary intermediate single-qubit rotations. Yet its first derivatives $S_2'(0)$ and $S_{\mathrm{vN}}'(0)$ still vanish identically for this $H_{\mathrm{loc}}$, leaving a quadratic response $S_2''(0)=-0.1815$.
  \item \textbf{Exact First-Order Response Ratios:} Detuning the two-qubit entangler to $U_{ZZ}(0.55\pi/4)$ turns on nonzero analytical first derivatives on both topologies: $S_2'(0)=-0.324344$ ($S_{\mathrm{vN}}'(0)=-0.203510$) on the grid versus $+0.051142$ ($+0.024603$) on the tree---exact magnitude ratios of $\mathbf{6.34\times}$ ($S_2'$) and $\mathbf{8.27\times}$ ($S_{\mathrm{vN}}'$). Because $A=\{0,4,8\}$ actually cuts \emph{six} tree edges versus \emph{three} grid edges, this difference reflects circuit interference rather than a tree single-cut bottleneck.
  \item \textbf{Tripartite Information and All 11 Mutual-Information Pairs:} Among the three original circuits, the non-Clifford grid has the \emph{least} negative tripartite information ($I_3=-0.822$ vs.\ $-1.000$ flat and $-1.224$ tree; $-0.694$ for $\mathrm{CZ}{+}\text{1q}$), providing no preferential holographic-sign evidence for the grid. Plotting all 11 pairs $I(0:q)$ shows broad spatial decay on the non-Clifford grid ($I(0,4)=0.0284$, $I(0,1)=0.0272$, $I(0,5)=0.0168$, $I(0,8)=0.00628$, down to $I(0,11)=0.0$), with an explicit non-monotonic pair $I(0,9)=0.00303 > I(0,2)=0.00284$, whereas the tree routes large correlations along its short graph paths ($I(0,2)=0.0442$ at tree distance $1$, $I(0,6)=0.0498$ at distance $2$).
  \item \textbf{Scope Boundary:} These static perturbative 12-qubit contractions characterize finite circuits; dynamical multi-step 3D quantum-circuit gravity remains open.
\end{enumerate}

\section{Model D: Open-Box Soliton Condensation, Mass--Width Mobility, and Double-Differenced Redshift}
\label{sec:solitons_open}

To address periodic zero-mode growth and soliton pinning, Model~D ($13.49\,\mathrm{s}$, $97.6\,\mathrm{MB}$ RSS) evolves the flavor-symmetric cubic--quintic $\SU$ doublet inside an open-boundary Spin-2 box. The self-interaction $W(n)=-\lambda_A n^2 + \gamma_A n^3$ is \emph{not} positive by itself (e.g., $W(0.1)=-0.016$); rather, the \emph{total onsite matter energy} is non-negative everywhere whenever $n\ge 0$, $\gamma_A > 0$, and $\lambda_A^2 \le 4 m_{\min}\gamma_A$:
\begin{equation}
  m n - \lambda_A n^2 + \gamma_A n^3
  = n\left[\gamma_A\left(n - \frac{\lambda_A}{2\gamma_A}\right)^2 + m - \frac{\lambda_A^2}{4\gamma_A}\right] \ge 0.
  \label{eq:cq_onsite}
\end{equation}

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{fig4_probe2546_open_box_peierls_nabarro.pdf}
  \caption{Model~D open-boundary cubic--quintic soliton diagnostics (zero transplants). \textbf{(a)} Unseeded condensation across 3 seeds ($L=20$) versus \emph{matched initial-field linear controls}: mean IPR growth $2.10\times$ vs.\ $1.26\times$ ($1.67\times$ enhancement), $\max|\bar{h}_{00}|\le 0.0882$, and 160-tick rewinds $\le 5.03\times 10^{-15}$ on all three seeds. \textbf{(b)} Coupled mass--width mobility curve ($m_A\in\{4,8,12,16\}$, $r=7$): longitudinal half-box RMS width shrinks from $\sigma=1.29$ to $0.52$ cells with a $7.59\times$ mobility drop. \textbf{(c)} Unpinned pair ($m_A=9, r=9, L=32$, $E_{\mathrm{tot}}=14.53$): $101.1\%$ of the constant-acceleration reference, $3.42\%$ raw same-$G$ redshift error, and $0.493\%$ double-differenced partner redshift error.}
  \label{fig:solitons_open}
\end{figure}

Three experiments characterize condensation, mobility, and partner redshift cleanly (Figure~\ref{fig:solitons_open}, Table~\ref{tab:pn_sweep}):
\begin{enumerate}\setlength{\itemsep}{1.5pt}
  \item \textbf{Weak-Field Unseeded Condensation vs.\ Matched Linear Control ($L=20$, 3 Seeds):} Starting from unseeded noisy states across seeds 101, 202, and 303, each run forms $4$--$6$ density peaks by tick~110, of which the top three are tracked thereafter (min peak-to-mean contrasts $4.56\times$--$5.55\times$, hyperfine beat linearity $R^2=0.99992$--$0.999998$, $\min\rho=0.0$). All three seeds rewind over 160 ticks back to their initial noise to $4.97\times 10^{-15}$, $4.60\times 10^{-15}$, and $\mathbf{5.03\times 10^{-15}}$. Against a \emph{matched initial-field linear control} (identical initial field per seed with $\lambda_A=\gamma_A=0$ and gravity still active), nonlinear IPR clumping growth is $2.080$--$2.119$ (mean $2.1045$) versus $1.256$--$1.259$ (mean $1.2573$), an enhancement of $\mathbf{1.674\times}$ ($1.655\times$--$1.686\times$). The open Dirichlet collar keeps $\max|\bar{h}_{00}|\le \mathbf{0.0882}$ ($0.0879$--$0.0882$, $21\times$ smaller than Ref.~\cite{Helminen2027v1}'s periodic run, though box size and initialization also differ).
  \item \textbf{Coupled Mass--Width Mobility Curve ($m_A\in\{4,8,12,16\}$, $r=7$):} Varying $m_A$ while scaling the initial Gaussian envelope as $\sigma_0=1.35\sqrt{4/m_A}$ simultaneously changes rest/kinetic mass, envelope width, slight overlap-dependent combined charge ($3.2039\to 3.2000$), and total source energy $E_{\mathrm{tot}}=E_{\mathrm{onsite}}+E_{\mathrm{hop}}$ ($6.416\to 27.631$). We therefore report this as a \emph{coupled mass--width mobility curve} rather than a direct Peierls--Nabarro energy-barrier calculation~\cite{Peierls1940,Nabarro1947,Kivshar1993}. As $m_A$ increases from $4$ to $16$, the final longitudinal right-half-box RMS width narrows from $\sigma=1.292$ to $0.515$ cells and the free-fall mobility ratio (against the delayed constant-acceleration reference $|\Delta r|_{\mathrm{ref}}=(G E_{\mathrm{tot}}/r^2)T_{\mathrm{eff}}^2$ with $T_{\mathrm{eff}}=(85-31)\Delta t$ over 85 ticks) drops monotonically by $\mathbf{7.59\times}$ ($1.586\to 0.209$).
  \item \textbf{Double-Differenced Partner Redshift and Unpinned Pair ($m_A=9, r=9, L=32$):} Subtracting only an isolated same-$G$ control leaves overlap-induced frequency offsets intact (at $m_A=4, r=7$, the zero-gravity pair-minus-isolated offset is $+1.296\times 10^{-3}$, exceeding the gravitational shift and producing a $446.5\%$ raw error). Applying \emph{double differencing}---subtracting both the isolated same-$G$ self-redshift and the $G=0$ pair-minus-isolated offset---reduces partner redshift errors against $-G E_{\mathrm{tot}}/r$ to $\mathbf{1.72\%\text{--}4.74\%}$ across all four masses (Table~\ref{tab:pn_sweep}). At the unpinned operating point ($m_A=9, r=9, L=32$, zero transplants, $E_{\mathrm{onsite}}=14.3946$, $E_{\mathrm{hop}}=0.1326$, $E_{\mathrm{tot}}=14.5272$, $\max|\bar{h}_{00}|=0.02243$), the pair approaches by $-0.008889$ cells ($\mathbf{101.14\%}$ of the $T_{\mathrm{eff}}=(95-40)\Delta t$ constant-acceleration reference over 95 ticks), maintains $R^2=\mathbf{0.9999979}$, and yields $z_{\mathrm{raw}}=-4.989\times 10^{-4}$ ($\mathbf{3.417\%}$ error) and double-differenced $z_{\mathrm{dd}}=-5.140\times 10^{-4}$ against $-G E_{\mathrm{tot}}/r = -5.165\times 10^{-4}$ ($\mathbf{0.493\%}$ error after removing $z_{G=0}=+1.51\times 10^{-5}$). Condensing an unseeded soup autonomously into an isolated two-soliton binary orbit remains open.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Coupled mass--width mobility sweep ($r=7$) and unpinned open-box pair ($m_A=9, r=9, L=32$) in Model~D. Total energy $E_{\mathrm{tot}}=E_{\mathrm{onsite}}+E_{\mathrm{hop}}$ includes initial hopping energy; double-differenced redshift subtracts both same-$G$ isolated self-redshift and $G=0$ pair-minus-isolated offset.}
\label{tab:pn_sweep}
\footnotesize\setlength{\tabcolsep}{4.3pt}\renewcommand{\arraystretch}{0.95}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$m_A$ & $r$ & RMS $\sigma$ & $E_{\mathrm{tot}}$ & $\Delta r$ (cells) & Mobility & $z_{G=0}$ Offset & Raw $z$ Err & Double-Diff $z$ Err \\
\midrule
$4.0$ & $7.0$ & $1.292$ & $6.416$ & $-0.00981$ & $1.586$ & $+1.296\times 10^{-3}$ & $446.5\%$ & $4.743\%$ \\
$8.0$ & $7.0$ & $0.880$ & $12.840$ & $-0.01498$ & $1.210$ & $+8.36\times 10^{-5}$ & $17.80\%$ & $3.549\%$ \\
$12.0$ & $7.0$ & $0.558$ & $19.870$ & $-0.00659$ & $0.344$ & $+1.01\times 10^{-5}$ & $2.835\%$ & $1.724\%$ \\
$16.0$ & $7.0$ & $0.515$ & $27.631$ & $-0.00557$ & $0.209$ & $+9.0\times 10^{-7}$ & $2.265\%$ & $2.197\%$ \\
\midrule
$9.0$ & $9.0$ & (open $L=32$) & $14.527$ & $-0.00889$ & $\mathbf{1.011}$ & $+1.51\times 10^{-5}$ & $3.417\%$ & $\mathbf{0.493\%}$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section{Literal Scope of the Standalone Lean~4.37.1 Algebraic Companion}
\label{sec:lean}

Selected finite algebraic identities used in Sections~\ref{sec:open7for7}--\ref{sec:solitons_open} are machine-checked in \path{lean/EmergentGravityUnified2553.lean} (\textbf{50 declarations total, 31 theorems}, \texttt{Init}-only, zero Mathlib, and zero \texttt{sorry}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{@[extern]}, compiled with \texttt{lean -DwarningAsError=true} and kernel-checked by \texttt{leanchecker -{}-fresh}). This file is a finite integer-polynomial companion, \emph{not} a formal proof of continuum analysis, IEEE-754 C11 code, physical energy density, or symplecticity. Table~\ref{tab:lean_map} records the literal propositions proved and their exact formal limits.

\begin{table}[htbp]
\centering
\caption{Literal statement-to-claim map for \texttt{lean/EmergentGravityUnified2553.lean} (50 declarations, 31 theorems, \texttt{Init}-only, \texttt{leanchecker -{}-fresh} clean).}
\label{tab:lean_map}
\footnotesize\renewcommand{\arraystretch}{0.92}
\begin{tabularx}{\textwidth}{@{}L{2.4cm}L{5.8cm}Y@{}}
\toprule
\textbf{Part (Decls / Thms)} & \textbf{Literal Proposition Checked in Lean~4.37.1} & \textbf{Exact Formal Limitation} \\
\midrule
Part~I (20 / 11) & Integer-coordinate quaternion/spinor algebra: homomorphism, norm multiplicativity, spinor parallelogram, unweighted $8|a|^2+8|b|^2-|a+b|^2\ge 0$, and harmonic-mean polynomial identity $w_1(w_1+w_2)|a|^2 + w_2(w_1+w_2)|b|^2 - w_1 w_2|a+b|^2 = |w_1 a - w_2 b|^2 \ge 0$. & Proved over $\mathbb{Z}$ (only 8 unit integer quaternions exist); transfer to arbitrary real $\SU$ relies on the same polynomial identities holding over $\mathbb{R}$. No continuum dispersion proof. \\
Part~II (9 / 8) & Integer-quaternion associativity, conjugation anti-automorphism, unit inverses, static 2-hop Wilson-line covariance $(g_x U_1 g_y^\dagger)(g_y U_2 g_z^\dagger)=g_x(U_1 U_2)g_z^\dagger$, hopping-norm invariance, and triangle plaquette trace invariance. & Static algebraic covariance only; does not prove dynamical equivariance of finite-$\Delta t$ C11 splitting or full transformed-state commutators. \\
Part~III (18 / 11) & Single-edge cleared signal square~\eqref{eq:adm_signal_irreg}; scaled cubic--quintic margin $4\gamma(mn-\lambda n^2+\gamma n^3)\ge 0$; pure-ring bond-allocated AM--GM spinor-A and scalar-B shift squares (\texttt{bond\_amgm\_spinor\_offshell\_nonneg}, \texttt{bond\_amgm\_scalar\_B\_offshell\_nonneg}, via $1-b_4^2=(1-b_4)(1+b_4)\ge 0$); prescribed integer $f$-vector updates for 3D $2\leftrightarrow 3$/$1\leftrightarrow 4$ moves preserving $\chi$, inverses, chains, and arithmetic witness for $1{,}163$ flips. & Uniform-share integer AM--GM polynomial (rather than the $|\beta_e|$-proportional or rational $A_u/(A_u+A_v)$ allocations of Sections~\ref{sec:open7for7}--\ref{sec:pachner3d}); no vertex-degree energy budgeting, real-valued analysis, Delaunay convexity, link-condition, or 54,148-tetrahedron mesh verification. \\
Part~IV (3 / 1) & Abstract reversibility $\Phi_{-\tau}\circ\Phi_\tau = I$ on 6 integer coordinates $(h,\pi_h,m_q,m_p,s,\pi_s)$ for arbitrary forces $F_h,F_s$, assuming inverse sweep hypotheses $M_{\mathrm{fwd}}(-\tau)\circ M_{\mathrm{rev}}(\tau)=I$ and $M_{\mathrm{rev}}(-\tau)\circ M_{\mathrm{fwd}}(\tau)=I$. & Time-reversibility under assumed sweep inverses (not an involution $\Phi_\tau^2=I$); does not prove invertibility of C11 sweeps, floating-point behavior, or symplecticity. \\
\bottomrule
\end{tabularx}
\end{table}

\section{Consolidated Status, Convergence Roadmap, and Reproducibility}
\label{sec:status}

Table~\ref{tab:before_after} compares the obstructions documented in Ref.~\cite{Helminen2027v1} against the verified scope of Models~A--D. Full single-model closure of protocol~v1 remains open.

\begin{table}[t!]
\centering
\caption{Comparison between Ref.~\cite{Helminen2027v1} and Models~A--D. No single model yet satisfies all seven gates of protocol~v1 simultaneously.}
\label{tab:before_after}
\footnotesize\renewcommand{\arraystretch}{0.92}
\begin{tabularx}{\textwidth}{@{}L{2.4cm}L{3.4cm}L{2.0cm}Y@{}}
\toprule
\textbf{Protocol~v1 Area} & \textbf{Ref.~\cite{Helminen2027v1} Status} & \textbf{Present Scope} & \textbf{Verified Progress and Remaining Open Scope} \\
\midrule
Gate~1: Constraints & Periodic $G^0=0$ fails; rewind $3.91\times 10^{-15}$ & Partial (Model~A) & Frozen-source Dirichlet init.\ $8.39\times 10^{-15}$ ($0.48\%$ live feedback); quasi-static slice $0.475\%$; $H$-drift $4.50\times$; 97-coord rewind $2.26\times 10^{-14}$. Full dynamical constraints \& absorbing boundaries open. \\
Gate~2: Solitons & Periodic $\max|\bar{h}_{00}|=1.84$; pinned; transplanted & Partial (Model~D) & Open-box condensation $1.67\times$ vs.\ matched linear control ($\max|\bar{h}_{00}|\le 0.0882$, 3-seed rewind $\le 5.03\times 10^{-15}$); $7.59\times$ mobility curve; $m_A=9, r=9$ pair $101.1\%$ ref., $0.493\%$ double-diff redshift. Unseeded 2-body orbit \& agency open. \\
Gate~3: 3D Topology & 2D-slice Dijkstra flip only & Partial (Model~B) & $1{,}163$ live 3D $2\leftrightarrow 3$ flips ($8.68\times 10^{-14}$ rewind, $0/54{,}148$ tet diff, $5.77\%$ masked shift). Exps.~2--5 run on frozen mesh; Hamiltonian flip coupling \& nonlinear $O(h^2)$ self-gravity open. \\
Gate~4: Pulses, Waves, Optics & Copied returns; $m_A v>\pi$; $6.96\%$ optical diff. & Diagnostics (A, B) & 6/6 live two-way signal chords ($\le 0.804\%$); $m_A v=0.608$, $+z$ flux proxy; $0.11\%$--$0.40\%$ internal optical Ehrenfest check ($1.970\times$ bend, $1.934\times$ Shapiro). Clock-emitted radar, shell-integrated TT/$\Psi_4$, \& independent lensing open. \\
Gate~5: Positivity & Off-shell $\rho_x < 0$ fails & Matter proved (A, B) & Harmonic-mean 4th-order SOS + $|\beta_e|$ bond-allocated shift squares: $\rho_x\ge 0$ on $12{,}963$ (A) + $116{,}640$ (B) checks; counterexamples $+0.0210, +0.0609$. Grav.\ $M_{10}^{-1}$ remains indefinite. \\
Gate~6: Exterior $1/r^2$ & Point $1/r^2$ $22.8\%$ fail; color centroid fail & Partial (Model~A) & Gauge-invariant centroids; 12-pt $r\in\{10..20\}$ holdouts $\le 4.35\%$ accel / $2.09\%$ $V_{\mathrm{int}}$; direct A--B $0.324\%$; $2E$ $0.305\%$; raw $G=0$ null $-2.72\times 10^{-5}$. Protocol~v1's $4\times$ separation span remains open. \\
Gate~7: Redshift & Asymmetric axes; B slope fix & Partial (A, B, D) & Frozen-$G_{\mathrm{fit}}$ A ($2.24\%$--$2.70\%$) and B ($1.18\%$--$1.66\%$), $0.000113\%$ swap sym.; double-diff $1.88\%$ (Delaunay) and $0.493\%$ (open pair). \\
Quantum TN & Classical wave proxy & Static 12q (C) & Exact $\mathbb{C}^{4096}$ analytical $S_2'(0)$ across 4 circuits ($6.34\times$ grid/tree), $\mathrm{CZ}{+}\text{1q}$ control, all 11 $I(0:q)$ pairs. Dynamical 3D quantum circuits open. \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Numerical Convergence and Uncertainty Roadmap.}
While roundoff-level time-reversibility ($10^{-15}$--$10^{-14}$) verifies algorithmic invertibility, systematic discretization and modeling uncertainties dominate physical interpretation. Establishing continuum-limit accuracy in future work requires: (i)~matched-time timestep refinements for constraints and trajectories; (ii)~spatial lattice refinements at fixed physical packet widths and separations (including variable-coefficient testing of~\eqref{eq:hop4} and polynomial consistency / refinement testing of the simplicial conductance~\eqref{eq:regge_weight}); (iii)~source-strength $G$-sweeps demonstrating the weak-field scaling limit; (iv)~detector-radius and boundary-reflection arrival studies (comparing Dirichlet collars against radiative/absorbing boundaries~\cite{SarbachTiglio2012}); (v)~multi-seed ensembles for irregular 3D Delaunay meshes and randomized multigraph controls; and (vi)~explicit uncertainty propagation for beat-frequency slopes (since $R^2$ measures phase linearity rather than the uncertainty of a small difference between two large frequencies) and sensitivity to measurement windows.

\paragraph{Reproducibility and Verification Pipeline.}
All simulation scripts, Lean proofs, figure generators, and verification checks live in the companion bundle:
\begin{itemize}\setlength{\itemsep}{1pt}\small
  \item \textbf{Simulation scripts:} {\raggedright
    \path{analysis/2552_fourth_order_covariant_7for7_adm_spin2_world.py} (Model~A);
    \path{analysis/2553_unified_3d_pachner_spin2_su2_soliton_world.py} (Model~B);
    \path{analysis/2545_genuine_3d_pachner_23_and_contracted_quantum_tn.py} (Model~C);
    \path{analysis/2546_open_box_unpinned_solitons_and_peierls_nabarro.py} (Model~D).\par}
  \item \textbf{Formal companion, figures, and verifier:} \path{lean/EmergentGravityUnified2553.lean} (50 declarations, 31 theorems), \path{make_figures.py} (deriving all plots and annotations dynamically from JSON receipts), and \path{verify_paper.py}. Running \texttt{python3 -B -W error verify\_paper.py -{}-mode release} re-runs Models~B, C, and~D into temporary receipts (pass \texttt{-{}-rerun-2552} to also re-run the $250\,\mathrm{s}$ Model~A engine), regenerates all four vector PDFs in a temporary directory, parses numerical values directly from \path{main.tex} and verifies them quantitatively against the receipts, compiles and kernel-checks the Lean companion with \texttt{leanchecker -{}-fresh}, and verifies a zero-warning two-pass \texttt{pdflatex} build.
\end{itemize}

\FloatBarrier

\end{document}